\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage{enumitem}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Long gaps in sums of two squares with binomial and Catalan summands},
  pdfsubject={Additive number theory},pdfauthor={Haoqian Pan}}
\usepackage[letterpaper,textwidth=34pc,textheight=53pc,centering,headheight=14pt,headsep=17pt]{geometry}
\setlist[enumerate]{leftmargin=2.1em,label=\textup{(\roman*)},itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\A}{\mathcal A}
\newcommand{\Pp}{\mathcal P}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\rep}{\mathcal R}
\newcommand{\e}{\mathrm e}
\newcommand{\one}{\mathbf 1}
\newcommand{\fr}[1]{\left\{#1\right\}}
\DeclareMathOperator{\supp}{supp}

\title[Long gaps with binomial and Catalan summands]{Long gaps in sums of two squares\\
  with binomial and Catalan summands}
\author{Haoqian Pan}
\address{School of Mathematical Sciences, Key Laboratory of MEA (Ministry of
  Education) \& Shanghai Key Laboratory of PMMP, and Nantong Institute for
  Applied Mathematics and Artificial Intelligence, East China Normal
  University, Shanghai 200241, China}
\address{China Communications Information \& Technology Group Co.,
  Ltd.,\newline Beijing 101399, China}
\email{52215500040@stu.ecnu.edu.cn}
\date{}

\begin{document}
\begin{abstract}
Let $\mathcal U$ consist of the central binomial coefficients, the Catalan
numbers and the middle entries in the odd rows of Pascal's triangle. Fix
$h\ge1$. For every $0<\delta<2^{-h}$ and every $\varepsilon>0$, each
sufficiently large interval $[X,2X]$ contains at least $X^{1-\varepsilon}$
pairwise disjoint intervals of length $\lfloor(\log X)^\delta\rfloor$. No
integer in any of these intervals can be written as the sum of two squares
and at most $h$ elements of $\mathcal U$.
For any positive integer modulus no greater than this length, the starting
points can be chosen to form an arithmetic progression in any prescribed
residue class. We prove a quantitative version for a larger family
containing all equal-block multinomial coefficients and certain
Fuss--Catalan numbers with varying parameters. A prime dividing several
summands allows us to rule out many representations with a single
congruence.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Write $\N_0=\{0,1,\ldots\}$ and put
\[
 B_n=\binom{2n}{n},\qquad C_n=\frac{1}{n+1}\binom{2n}{n},\qquad
 D_n=\binom{2n+1}{n}\qquad(n\in\N_0).
\]
In 2018 Sun~\cite{Sun} asked whether every integer greater than one is a
sum of two squares and two central binomial coefficients. He asked the
same question for $C_n$ and for $D_n$. All three questions now have
explicit counterexamples~\cite{Odd,Central,Catalan}. The examples for the
central binomial coefficients and the odd-row entries are
$210107364447$ and $800322180$, respectively. The Catalan certificate
gives a $1149$-digit example. A counterexample for one sequence may admit
a representation when we allow terms from another.

We allow any fixed number of additional summands, each drawn from any of
the three sequences. Set
\[
 \U=\{B_n,C_n,D_n:n\in\N_0\}.
\]
For $\A\subseteq\N_0$ and an integer $h\ge1$, define
\begin{equation}\label{eq:rep}
 \rep_h(\A)=
 \left\{x^2+y^2+\sum_{j=1}^{h}u_j:
       x,y\in\Z,\quad u_j\in\A\cup\{0\}\right\}.
\end{equation}
We allow repetitions. In particular, $\rep_2(\U)$ contains all three sets
in Sun's questions. We prove that its complement contains arbitrarily long
intervals. The same conclusion holds when $2$ is replaced by any fixed
$h$.

Throughout, $X$ is a positive integer and $\log$ denotes the natural
logarithm. An interval $[a,a+H)$ with integral endpoints stands for
its $H$ integer points. Given $\delta,\eta>0$, write
\begin{equation}\label{eq:HL}
 K=\log X,\qquad H=\lfloor K^\delta\rfloor,\qquad
 L=\left\lceil X\exp(-K^\eta)\right\rceil.
\end{equation}

\begin{theorem}\label{thm:main}
Fix $h\ge1$ and suppose that $0<2^h\delta<\eta<1$.
For all sufficiently large $X$ there are integers $a\ge X$ and $M>H$
such that
\begin{equation}\label{eq:cop}
 (M,q)=1\qquad(1\le q\le H)
\end{equation}
and, for each integer $0\le j<HL$,
\begin{equation}\label{eq:gaps}
 a+Mj+H\le 2X,\qquad
 [a+Mj,a+Mj+H)\cap\rep_h(\U)=\varnothing .
\end{equation}
\end{theorem}

The progression in the theorem works simultaneously for all the moduli in
\eqref{eq:cop}. Fix $q$ in this range and $b\in\Z$. There is a unique
$j_0\in[0,q)$ such that $a+Mj_0\equiv b\pmod q$. Since the indices
$j_0+q\ell$, $0\le\ell<L$, are all less than $HL$, they give $L$ intervals
starting in the prescribed class. All the original intervals are pairwise
disjoint because $M>H$.

\begin{corollary}\label{cor:many}
Fix $h\ge1$, $0<\delta<2^{-h}$ and $\varepsilon>0$.
For every sufficiently large $X$, every $1\le q\le H$ and every
$b\in\Z$, there are at least $\lceil X^{1-\varepsilon}\rceil$
pairwise disjoint intervals of length $H$ in $[X,2X]$ avoiding
$\rep_h(\U)$. Their starting points form an arithmetic progression
in the class $b\bmod q$.
\end{corollary}

\begin{proof}
Choose $2^h\delta<\eta<1$. For sufficiently large $X$ we have
$K^\eta\le\varepsilon K$ and hence $L\ge\lceil X^{1-\varepsilon}\rceil$.
The result follows by selecting the corresponding subprogression in
Theorem~\ref{thm:main}.
\end{proof}

In particular, for any prescribed length $T$, lower bound $N_0$
and residue class $b\bmod q$ there is an $N\ge N_0$ in that class
such that
\[
 N+t\ne x^2+y^2+u+v
 \qquad(0\le t<T,\quad x,y\in\Z,\quad u,v\in\U\cup\{0\}).
\]
To see this, take $h=2$, fix any $0<\delta<1/4$ and choose $X\ge N_0$
sufficiently large that $H\ge\max(T,q)$. This count of gaps does not imply
that the complement of $\rep_h(\U)$ has positive lower density. Nor does
the proof give a numerical threshold for $X$.

\subsection{Varying parameters}
We next allow all equal-block multinomial coefficients and impose
polynomial bounds on the number and size of the Fuss--Catalan parameters.
Define
\[
 W_d(n)=\frac{(dn)!}{(n!)^d}\quad(d\ge2),\qquad
 F_k(n)=\frac{1}{kn+1}\binom{(k+1)n}{n}\quad(k\ge1).
\]
Here $n\ge1$. Thus $W_2(n)=B_n$ and $F_1(n)=C_n$.
For a finite set $T\subseteq\N_0$ and a sequence $E=(E_n)_{n\ge1}$
of finite sets of positive integers, put
\begin{equation}\label{eq:family}
 \begin{split}
 \A(T,E)={}&\U\cup T\cup\{W_d(n):d\ge2,\ n\ge1\}\\
            &{}\cup\{F_k(n):n\ge1,\ k\in E_n\}.
 \end{split}
\end{equation}

\begin{theorem}\label{thm:mixed}
Let $r\ge1$ and $A,C\ge0$ be fixed. Suppose that, for every $n\ge1$,
\begin{equation}\label{eq:parameters}
 |E_n|\le Cn^{r-1},\qquad k\le Cn^A\quad(k\in E_n).
\end{equation}
If $h\ge1$ is fixed and $0<(r+1)^h\delta<\eta<1$, then
Theorem~\ref{thm:main} holds with $\U$ replaced by $\A(T,E)$.
\end{theorem}

Taking $T=\varnothing$ and all $E_n=\varnothing$ gives
Theorem~\ref{thm:main} by inclusion. For $E_n=\{n^2\}$ we may still take
$r=1$, just as for a fixed finite set of parameters. For
$E_n=\{1,\ldots,n\}$ we may take $r=2$. The conclusion would fail if we
allowed all positive $k$ even at $n=2$, since $F_k(2)=k+1$.

\subsection{The argument}
For sums of two squares alone, congruence constructions give gaps
of logarithmic size along a sequence of scales. See, for example,
Dietmann, Elsholtz, Kalmynin, Konyagin and Maynard~\cite{DEKKM}.
Our intervals must avoid many translates of the set of sums of two
squares. Even for central binomial coefficients alone, the bounds
$2^n\le B_n\le4^n$ show that there are $\asymp_h(\log X)^h$ ordered index
tuples satisfying $B_{n_1}+\dots+B_{n_h}\le X$. Assigning a separate prime
to each tuple at each position would give a modulus whose logarithm is at
least of order $H(\log X)^h$, which exceeds $\log X$.

The identities
\[
 B_n=(n+1)C_n,\qquad D_n=(2n+1)C_n
\]
suggest how to use one prime for many tuples. If a prime divides all the
large summands in a proposed representation, only the small summands and
the position in the interval enter the congruence modulo that prime. The
covering criterion in Section~\ref{sec:cover} makes this observation
precise and accounts for the exponent $(r+1)^{-h}$. In
Section~\ref{sec:primes} we find such primes even when the indices satisfy
linear relations. In Section~\ref{sec:apply} we apply the criterion to
\eqref{eq:family}. We prove the requisite exponential sum estimate in
Section~\ref{sec:analytic}.

\section{A covering criterion}\label{sec:cover}

Suppose $p\equiv3\pmod4$ is prime. If $p\mid x^2+y^2$, then
$p\mid x$ and $p\mid y$, since $-1$ is a quadratic nonresidue
modulo $p$. Consequently, for any integers $N,t,s$, the two conditions
\begin{equation}\label{eq:obstruction}
 N+t\equiv s\pmod p,\qquad N+t\not\equiv s\pmod{p^2}
\end{equation}
rule out $N+t=x^2+y^2+s$. We seek one residue class for $N$ modulo each
$p^2$ such that, for every relevant pair $(t,s)$, at least one prime gives
\eqref{eq:obstruction}.

\begin{proposition}\label{prop:criterion}
Fix $h\ge1$, $r\ge1$ and $\A\subseteq\N_0$. Suppose that for
$Y\ge1$ there are finite sets $0\in\V(Y)\subseteq\N_0$ with the
following properties.
\begin{enumerate}
\item\label{it:size}
For each $\sigma>r$, we have $|\V(Y)|\le Y^\sigma$ for all sufficiently
large $Y$.
\item\label{it:cut}
For all sufficiently large $X$,
$\A\cap[0,2X]\subseteq\V((\log X)^2)$.
\item\label{it:prime}
For every $0<\alpha<\beta$, all sufficiently large real $K$, and every
$\boldsymbol u\in\V(K^2)^h$, at least $K^\alpha$ primes $p$ satisfy
\begin{equation}\label{eq:tail}
 \begin{gathered}
 p\equiv3\pmod4,\qquad K^\alpha<p<K^\beta,\\
 p\mid u_j\quad\text{whenever }u_j\notin\V(K^\beta).
 \end{gathered}
\end{equation}
\end{enumerate}
If $0<(r+1)^h\delta<\eta<1$, then Theorem~\ref{thm:main} holds with
$\U$ replaced by $\A$.
\end{proposition}

\begin{proof}
Choose $\sigma>r$ and $\lambda>\delta$ so close to $r$ and $\delta$,
respectively, that $(\sigma+1)^h\lambda<\eta$. For $0\le i\le h$ put
\[
 a_i=(\sigma+1)^i\lambda,\qquad
 \tau=\frac{\lambda-\delta}{2},\qquad
 \alpha_i=a_i-\tau .
\]
Let $\Pp_i$ be the set of primes $p\equiv3\pmod4$ in
$(K^{\alpha_i},K^{a_i})$. Since $a_{i+1}-a_i=\sigma a_i>\tau$, these
intervals are pairwise disjoint. Moreover, $\alpha_0>\delta$ ensures that
every prime we use exceeds $H$.

\smallskip
\noindent\emph{The small summands.}
To record the possible sums of the small summands, define
\[
 S_0=\{0\},\qquad S_{i+1}=S_i+\V(K^{a_i})\quad(0\le i<h),
\]
where $+$ denotes set addition. Start with an ordered tuple
$\boldsymbol u\in\V(K^2)^h$ and mark all positions as unused. At step $i$
remove any unused position $j$ satisfying $u_j\in\V(K^{a_i})$. Stop when
no such position remains, including the case in which all positions have
been removed. If we stop after $i$ removals and $J$ is the set of unused
positions, then
\begin{equation}\label{eq:split}
 s=\sum_{j=1}^h u_j=v+\sum_{j\in J} u_j,\qquad
 v\in S_i,\qquad u_j\notin\V(K^{a_i})\quad(j\in J).
\end{equation}
Equal terms cause no difficulty, since we remove one position at a time.
By \ref{it:size} and the geometric progression defining $a_i$,
\begin{equation}\label{eq:cost}
 H|S_i|\le K^{\delta+\sigma\sum_{j<i}a_j}
         =K^{\delta+a_i-\lambda}
         =K^{\alpha_i-\tau}.
\end{equation}
The exponent on the right is thus strictly smaller than the exponent in
the lower bound for the number of primes in \ref{it:prime}.

\smallskip
\noindent\emph{One choice for all tuples.}
For each $i$ and each $p\in\Pp_i$, choose a pair $(v',t')$ uniformly from
$S_i\times\{0,\ldots,H-1\}$. Independently of this pair, choose a uniform
bit $z\in\{0,1\}$. Make these choices independently for distinct primes
and impose
\begin{equation}\label{eq:lift}
 N\equiv v'-t'+pz\pmod{p^2}.
\end{equation}
Fix $\boldsymbol u$ and $0\le t<H$, and decompose the sum as in
\eqref{eq:split}. By property~\ref{it:prime} with
$(\alpha,\beta)=(\alpha_i,a_i)$, at least $K^{\alpha_i}$ primes in $\Pp_i$
divide every $u_j$ with $j\in J$. This applies also when $J=\varnothing$.

For each such prime, choosing $(v',t')=(v,t)$ gives $N+t\equiv s\pmod p$.
The two values of $z$ yield residues differing by $p$ in \eqref{eq:lift},
so at most one of them gives $N+t\equiv s\pmod{p^2}$. Thus
\eqref{eq:obstruction} holds at this prime with probability at least
$(2H|S_i|)^{-1}$. By independence across primes and \eqref{eq:cost}, the
probability that every one of these primes fails is at most
\[
 \exp\left(-\frac{K^{\alpha_i}}{2H|S_i|}\right)
 \le \exp(-K^\tau/2).
\]
There are at most $H|\V(K^2)|^h\le K^{\delta+2\sigma h}$ choices of $t$
and $\boldsymbol u$. Summing the failure probabilities over these choices
gives a quantity tending to zero. We can therefore fix one system of
residues that works for all of them.

\smallskip
\noindent\emph{The progression.}
The Chinese remainder theorem combines these congruences into a single
residue class modulo
\[
 M=\prod_{i=0}^h\ \prod_{p\in\Pp_i}p^2 .
\]
Applying \ref{it:prime} to the zero tuple shows that the product is
nonempty. Hence $M>H$, and \eqref{eq:cop} holds. Since the primes in the
product are distinct and all are less than $K^{a_h}$,
\begin{equation}\label{eq:budget}
 \log M\le 2K^{a_h}a_h\log K=o(K^\eta).
\end{equation}
Let $a$ be the least solution greater than or equal to $X$, so that
$a<X+M$. Since $X\exp(-K^\eta)\to\infty$ and $\log H=O(\log K)$,
\[
 \frac{MHL+H}{X}
 \le 2H\exp\bigl(\log M-K^\eta\bigr)+\frac{H}{X}=o(1).
\]
It follows that $a+Mj+H\le2X$ for every $0\le j<HL$. Suppose an integer in
one of these intervals had a representation of the form \eqref{eq:rep}. By
nonnegativity, each summand would be at most $2X$. By
property~\ref{it:cut} and the inclusion $0\in\V(K^2)$, the tuple would
then be one of those excluded by \eqref{eq:obstruction}.
\end{proof}

\begin{remark}\label{rem:two}
For $h=2$ and $r=1$, the three upper exponents $a_0,a_1,a_2$ can
be chosen arbitrarily close to $\delta,2\delta,4\delta$ from above.
The first range of primes treats two large summands. The second must
also distinguish one small summand, and the third must allow for
both. The condition $4\delta<\eta$ leaves room for the last range
in \eqref{eq:budget}.
\end{remark}

\section{Common prime divisors}\label{sec:primes}

For $t\in\R$ write $\e(t)=\exp(2\pi i t)$ and let $\{t\}$ denote
its fractional part. In this section $p$ always denotes a prime.

\begin{proposition}\label{prop:recip}
Fix coprime integers $a,q$ with $q\ge1$, and fix $\xi,B>0$.
Uniformly for real $w$ satisfying $P^\xi\le |w|/P\le P^B$,
\begin{equation}\label{eq:recip}
 \sum_{\substack{P<p\le2P\\p\equiv a\pmod q}}\e(w/p)
       =o(P/\log P)\qquad(P\to\infty).
\end{equation}
\end{proposition}

Matom\"aki, Radziwi\l\l, Shao, Tao and
Ter\"av\"ainen~\cite[Section~4]{MRSTT} also estimate sums over primes with
reciprocal phases in their work on repeated binomial coefficients. Here
the modulus is fixed and the frequencies lie in a polynomial range. We
prove Proposition~\ref{prop:recip} in Section~\ref{sec:analytic}.

\subsection{A simultaneous fractional part condition}
Consider the case $m_2=2m_1+1$. The points $m_1/p$ and $m_2/p$ on $\R/\Z$
then satisfy a linear relation up to an error of $1/p$, so we cannot
expect the pair to be uniformly distributed on the full torus. We choose
the scale so that the limiting distribution is supported on a subgroup
meeting the required open box.

\begin{lemma}\label{lem:box}
Fix $d\ge1$, $c>0$, $0<\alpha<\beta$, $0<\rho<1$ and a reduced
residue class $a\bmod q$. For all sufficiently large $K$ and every
$\boldsymbol m=(m_1,\ldots,m_d)\in\N_0^d$ with $m_i\le K^c$,
there are at least $K^\alpha$ primes $p$ such that
\begin{equation}\label{eq:box}
 \begin{gathered}
 K^\alpha<p<K^\beta,\qquad p\equiv a\pmod q,\\
 \text{for each }i,\qquad m_i<p\quad\text{or}\quad
             \fr{m_i/p}>1-\rho .
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Suppose the assertion fails along a sequence $K\to\infty$, and let
$\boldsymbol m=\boldsymbol m(K)$ be the corresponding vectors. Passing to
a diagonal subsequence, we may assume that the limits
\begin{equation}\label{eq:scales}
 b_{\boldsymbol v}=\lim_{K\to\infty}
 \frac{\log(1+|\boldsymbol v\cdot\boldsymbol m|)}{\log K}
 \qquad(\boldsymbol v\in\Z^d)
\end{equation}
all exist. Each sequence is bounded, and there are only countably many
frequencies. Choose $\theta\in(\alpha,\beta)$ distinct from all these
limits and put $P=K^\theta$. For each coordinate we have either $m_i=o(P)$
or $m_i/P\to\infty$, as we see by taking $\boldsymbol v$ to be the
corresponding coordinate vector in \eqref{eq:scales}.

We may discard the coordinates in the first group, since $m_i<p$ for every
$P<p\le2P$ once $K$ is sufficiently large. If this leaves no coordinates,
the prime number theorem in arithmetic progressions suffices, for
\begin{equation}\label{eq:pnt}
 R_P=\#\{P<p\le2P:p\equiv a\pmod q\}
       \sim\frac{P}{\varphi(q)\log P},\qquad R_P/K^\alpha\to\infty .
\end{equation}
Otherwise, let $\boldsymbol n$ be the vector of the $s$ remaining
coordinates. We continue to write $b_{\boldsymbol v}$ for the limits on
$\Z^s$, extending each frequency by zero in the discarded positions.

On $\T^s=(\R/\Z)^s$ consider the probability measures
\[
 \nu_K=\frac1{R_P}
 \sum_{\substack{P<p\le2P\\p\equiv a\pmod q}}
 \delta_{\boldsymbol n/p\bmod1},
\]
where $\delta_z$ is the unit point mass at $z$. Pass to a subsequence on
which these measures converge weakly to a probability measure $\nu$, and
put
\[
 \Gamma=\{\boldsymbol v\in\Z^s:b_{\boldsymbol v}<\theta\}
        =\{\boldsymbol v\in\Z^s:\boldsymbol v\cdot\boldsymbol n=o(P)\}.
\]
The second description shows that $\Gamma$ is a subgroup. For
$\boldsymbol v\in\Gamma$, the phases
$\e(\boldsymbol v\cdot\boldsymbol n/p)$ tend uniformly to $1$ over the
primes in the sum. For each fixed $\boldsymbol v\notin\Gamma$ we have
$b_{\boldsymbol v}>\theta$. Hence
$P^\xi\le|\boldsymbol v\cdot\boldsymbol n|/P\le P^B$ for some $\xi,B>0$
and all sufficiently large $K$. Proposition~\ref{prop:recip} and
\eqref{eq:pnt} now give
\begin{equation}\label{eq:fourier}
 \int_{\T^s}\e(\boldsymbol v\cdot z)\,d\nu(z)=
 \begin{cases}
 1&\text{if }\boldsymbol v\in\Gamma,\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}

Let $G$ be the closed subgroup of $\T^s$ on which the characters indexed
by $\Gamma$ are all $1$. By \eqref{eq:fourier} we have $\nu(G)=1$, since
$\Gamma$ is countable and each such character has modulus one and mean
one. Translation by any element of $G$ preserves all Fourier coefficients
of $\nu$ and hence, by density of trigonometric polynomials, $\nu$ itself.
Thus $\supp\nu=G$, for the nonempty support lies in $G$ and is invariant
under all translations by elements of $G$.

To see that $G$ meets $(1-\rho,1)^s$, put
$V=\operatorname{span}_{\R}\Gamma$ and choose a basis of $V$ from
$\Gamma$. The orthogonal projection of $\boldsymbol n$ onto $V$ has norm
$o(P)$, since its scalar products with the fixed basis vectors are $o(P)$
and the Gram matrix is invertible. This is immediate if $V=\{0\}$. Each
coordinate of $\boldsymbol n$ exceeds $P$ by a factor tending to infinity.
Thus for some sufficiently late term of the sequence the vector
\[
 \boldsymbol w=\boldsymbol n-\operatorname{proj}_{V}\boldsymbol n
\]
has strictly positive coordinates. Choose $t>0$ so small that $t w_i<\rho$
for every $i$. Then $-t\boldsymbol w\bmod1$ lies in $G$ by orthogonality
and in $(1-\rho,1)^s$ by the choice of the scalar.

The box is open and has positive $\nu$-measure, so by weak convergence its
$\nu_K$-measure stays bounded away from zero along the subsequence. Since
$(P,2P]\subset(K^\alpha,K^\beta)$ for large $K$, \eqref{eq:pnt} gives more
than $K^\alpha$ primes satisfying \eqref{eq:box}, a contradiction.
\end{proof}

\subsection{Carries and shifted indices}
For nonnegative integers $u,v$, Legendre's formula gives
\begin{equation}\label{eq:legendre}
 v_p\binom{u+v}{u}=
 \sum_{\ell\ge1}
 \left(\left\lfloor\frac{u+v}{p^\ell}\right\rfloor
 -\left\lfloor\frac{u}{p^\ell}\right\rfloor
 -\left\lfloor\frac{v}{p^\ell}\right\rfloor\right).
\end{equation}
All terms are nonnegative, so the first term gives divisibility by $p$ if
$(u\bmod p)+(v\bmod p)\ge p$. For quotients we control the denominator by
adding a shifted coordinate in Lemma~\ref{lem:box}.

\begin{proposition}\label{prop:common}
Fix $h\ge1$, $c>0$, $0<\alpha<\beta$ and a reduced residue class
$a\bmod q$. For all sufficiently large $K$, take any integers
$n_j\ge0$, $k_j\ge1$ with $k_jn_j\le K^c$ for $1\le j\le h$.
There are at least $K^\alpha$ primes $p\equiv a\pmod q$ in
$(K^\alpha,K^\beta)$ for which both of the following hold
simultaneously for every $j$.
\begin{enumerate}
\item If $p\le n_j$, then $p$ divides each of
$B_{n_j},C_{n_j},D_{n_j}$ and $F_{k_j}(n_j)$.
\item For every integer $d\ge2$ with $p\le dn_j$, we have
$p\mid W_d(n_j)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:box} with $\rho=1/2$ to the $4h$ coordinates
\[
 n_j,\quad n_j+1,\quad k_jn_j,\quad k_jn_j+1
 \qquad(1\le j\le h),
\]
all of which are at most $K^{c+1}$ for large $K$. Fix one of the primes
given by the lemma and write $n=n_j$, $k=k_j$. If $p\le n$, then
$n\bmod p$ and $kn\bmod p$ both exceed $p/2$. Substituting $(u,v)=(n,n)$
and $(n,kn)$ in \eqref{eq:legendre} gives
\[
 p\mid B_n,\qquad p\mid\binom{(k+1)n}{n}.
\]
The shifted coordinates ensure that $p$ divides neither $n+1$ nor $kn+1$.
We may therefore divide by the respective denominators, and the first
assertion follows since $D_n=(2n+1)C_n$.

For the second assertion, suppose first that $n<p\le dn$. Then $p$ divides
$(dn)!$ but does not divide $n!$. If instead $p\le n$, the factor with
$i=2$ in
\begin{equation}\label{eq:multifactor}
 W_d(n)=\prod_{i=2}^{d}\binom{in}{n}
\end{equation}
is $B_n$ and is divisible by $p$.
\end{proof}

\section{Proof of the theorems}\label{sec:apply}

For $\A=\A(T,E)$ as in \eqref{eq:family}, take
\begin{equation}\label{eq:pool}
 \begin{split}
 \V(Y)={}&T\cup\{0,1\}\cup\{B_n,C_n,D_n:1\le n\le Y\}\\
 &{}\cup\{F_k(n):1\le n\le Y,\ k\in E_n\}\\
 &{}\cup\{W_d(n):d\ge2,\ n\ge1,\ dn\le Y\}.
 \end{split}
\end{equation}
For $W_d(n)$ we take $dn$ as the size parameter. The second assertion of
Proposition~\ref{prop:common} justifies this choice even when $n$ is
small.

\begin{lemma}\label{lem:growth}
For $n\ge1$, $k\ge1$ and $d\ge2$ one has
\[
 B_n\ge2^n,\qquad F_k(n)\ge C_n\ge 2^{n-1},\qquad
 W_d(n)\ge 2^{(d-1)n}.
\]
\end{lemma}

\begin{proof}
Each factor in $B_n=\prod_{j=1}^n(n+j)/j$ is at least $2$. For the Catalan
numbers we have $C_1=1$ and $C_{n+1}/C_n=(4n+2)/(n+2)\ge2$ for $n\ge1$.
The identity
\[
 nF_k(n)=\binom{(k+1)n}{n-1}
\]
shows that $F_k(n)$ is nondecreasing in $k$. It also implies that $F_k(n)$
is an integer, since $F_k(n)=\binom{(k+1)n}{n}-k\binom{(k+1)n}{n-1}$.
Finally, every factor in \eqref{eq:multifactor} is at least $B_n$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:mixed}]
We check the hypotheses of Proposition~\ref{prop:criterion} for the sets
in \eqref{eq:pool}. For $Y\ge1$, counting parameter choices with
multiplicity gives
\begin{align*}
 |\V(Y)|
 &\le |T|+2+3Y+C\sum_{1\le n\le Y}n^{r-1}
       +\sum_{1\le n\le Y}\left\lfloor\frac Yn\right\rfloor\\
 &\ll_{T,C,r} Y^r+Y\log(2Y).
\end{align*}
This proves \ref{it:size} for every $\sigma>r$. By Lemma~\ref{lem:growth}
and the inequality $D_n\ge C_n$, if any of $B_n,C_n,D_n,F_k(n)$ is at most
$2X$, then $n\le\log(4X)/\log 2$. For a multinomial coefficient the
corresponding bound is $dn\le2\log(2X)/\log 2$, since $d-1\ge d/2$. Both
upper bounds are at most $K^2$ for sufficiently large $X$, as required in
\ref{it:cut}.

To verify \ref{it:prime}, fix $0<\alpha<\beta$ and
$\boldsymbol u\in\V(K^2)^h$. For each $u_j$ choose one of its descriptions
in \eqref{eq:pool}. Assign $(n_j,k_j)=(0,1)$ to the fixed terms in
$T\cup\{0,1\}$, $(n,1)$ to $B_n,C_n,D_n$ and $W_d(n)$, and $(n,k)$ to
$F_k(n)$. For all sufficiently large $K$,
\[
 k_jn_j\le \max\{K^2,CK^{2(A+1)}\}\le K^{2A+3}.
\]
Apply Proposition~\ref{prop:common} in the class $3\bmod4$. If
$u_j\notin\V(K^\beta)$, then its chosen description has $n>K^\beta$ or, in
the case of $W_d(n)$, $dn>K^\beta$. In either case all the primes given by
the proposition divide $u_j$. This proves \eqref{eq:tail} uniformly in the
tuple. Proposition~\ref{prop:criterion} now gives Theorem~\ref{thm:mixed}.
Since $\U\subseteq\A(T,E)$, taking $T$ and all $E_n$ empty gives
Theorem~\ref{thm:main} with $r=1$.
\end{proof}

\section{Reciprocal phases over primes}\label{sec:analytic}

We prove Proposition~\ref{prop:recip}. Throughout this section the implied
constants may depend on the fixed parameters of the proposition. We give
the differencing argument in detail to show how the estimates remain
uniform in $w$ and in the endpoints of the summation intervals.

\subsection{An integer sum estimate}
We use the following form of van der Corput's method. For the general
method, see Graham and Kolesnik~\cite{GK}.

\begin{lemma}\label{lem:derivative}
Let $k\ge1$ be an integer and $0<\epsilon<1/2$. Let $I$ be an
interval of length at most $Y$, and let $f$ be a real $C^k$ function
on $I$. Suppose $f^{(k)}$ is monotone and
\[
 |f^{(k)}(x)|\asymp T Y^{-k}\quad(x\in I),\qquad
 Y^\epsilon\le T\le Y^{k-\epsilon}.
\]
Then for some $\sigma>0$ depending only on $k,\epsilon$,
\[
 \left|\sum_{n\in I\cap\Z}\e(f(n))\right|\ll Y^{1-\sigma}.
\]
The implied constant may also depend on the two derivative bounds.
\end{lemma}

\begin{proof}
We argue by induction, taking $Y$ sufficiently large. For $k=1$ we may
replace $f$ by $-f$ if necessary. The differences $\Delta_n=f(n+1)-f(n)$
are then monotone, bounded below by a constant times $T/Y$ and bounded
above by $1/2$. To see directly that the sum is $O(Y/T)$, write
\[
 \e(f(n))=\frac{\e(f(n+1))-\e(f(n))}{\e(\Delta_n)-1}
\]
and sum by parts up to the penultimate term. On the interval $[u,1/2]$,
where $0<u<1/2$, the multiplier
$(\e(t)-1)^{-1}=-\tfrac12-\tfrac i2\cot(\pi t)$ has total variation
$O(1/u)$.

Suppose $k\ge2$ and set
\[
 R=\left\lfloor Y^{1-\epsilon/2}
           \min\{1,Y^{k-1}/T\}\right\rfloor .
\]
Then $Y^{\epsilon/2}\ll R\le Y$. Write $S$ for the sum in the lemma and
extend its summand by zero. Averaging over $R$ shifts and applying
Cauchy's inequality, we obtain
\begin{equation}\label{eq:vdc}
 \frac{|S|^2}{Y^2}\ll \frac1R+
 \frac1R\sum_{1\le j<R}\frac1Y
 \left|\sum_{n\in I\cap(I-j)\cap\Z}
            \e\bigl(f(n+j)-f(n)\bigr)\right|.
\end{equation}
Indeed, the union of the supports of the shifts lies in an interval of
length at most $Y+R$. On expanding the square, each difference $j$ occurs
$R-|j|$ times.

The shifts with $j<RY^{-\epsilon/4}$ contribute $O(Y^{-\epsilon/4})$ to
the right-hand side. For each remaining shift, the $(k-1)$st derivative of
$f(x+j)-f(x)$ is the integral of $f^{(k)}$ from $x$ to $x+j$. This
derivative is monotone and has magnitude comparable to $(jT/Y)Y^{-(k-1)}$,
since $f^{(k)}$ has constant sign. Moreover,
\[
 Y^{\epsilon/4}\ll
 Y^{-3\epsilon/4}\min\{T,Y^{k-1}\}
 \ll \frac{jT}{Y}\le Y^{k-1-\epsilon/2}.
\]
We can therefore apply the induction hypothesis with $\epsilon/5$ in place
of $\epsilon$ to save a fixed power of $Y$ in each remaining inner sum.
Inserting these bounds in \eqref{eq:vdc} completes the induction.
\end{proof}

On any interval $I\subseteq[Y,2Y]$ the $k$th derivative of $v/x$ has
magnitude $\asymp_k (|v|/Y)Y^{-k}$. It follows that for any fixed
$u_0,u_1>0$ there is a $\sigma>0$ such that
\begin{equation}\label{eq:integer}
 \sum_{\substack{n\in I\cap\Z\\n\equiv b\pmod q}}\e(v/n)
       \ll Y^{1-\sigma}
 \quad\text{if}\quad Y^{u_0}\le |v|/Y\le Y^{u_1}.
\end{equation}
Indeed, after the substitution $n=q\ell+b$ the $k$th derivative gains only
the fixed factor $q^k$. Choose $k>u_1+1$ and $0<\epsilon<\min(u_0,1/2)$.
The estimate holds uniformly over all subintervals and residue classes. By
enlarging the exponent range slightly, we may also multiply either
frequency bound by a fixed positive constant.

\subsection{Decomposition of the prime sum}
Write $\Lambda$ for the von Mangoldt function, $\mu$ for the M\"obius
function, $\one$ for the constant function $1$ and $*$ for Dirichlet
convolution. We first show, uniformly for $P\le P'\le2P$, that
\begin{equation}\label{eq:mangoldt}
 \sum_{\substack{P<\ell\le P'\\\ell\equiv a\pmod q}}
       \Lambda(\ell)\e(w/\ell)\ll P^{1-\kappa}
\end{equation}
for some $\kappa>0$. Put $U=P^{1/4}$ and denote restrictions of arithmetic
functions by the subscripts $\le U$ and $>U$. We use the following form of
Vaughan's identity
\begin{equation}\label{eq:vaughan}
 \Lambda=\mu_{\le U}*\log
    -\mu_{\le U}*\one*\Lambda_{\le U}
    +\Lambda_{\le U}
    +(\mu_{>U}*\one)*\Lambda_{>U}.
\end{equation}
Indeed, $\log=\one*\Lambda$ and $\mu*\one$ is the convolution identity.

\smallskip
\noindent\emph{The terms with a short variable.}
In the first term let $m$ be the argument of $\mu_{\le U}$. In the second,
take the product of the arguments of $\mu_{\le U}$ and $\Lambda_{\le U}$
as $m$. In both cases $m\le U^2$, and the coefficient of this variable is
$O(\log(2m))$ by the identity $\sum_{d\mid m}\Lambda(d)=\log m$.
For fixed $m$ the variable $n$ ranges over a subinterval of $[Y,2Y]$ with
$Y=P/m\ge P^{1/2}$. The congruence $mn\equiv a\pmod q$ either has no
solution or determines a single class of $n\bmod q$. Taking $v=w/m$ gives
\[
 Y^\xi\le |v|/Y=|w|/P\le Y^{2B}.
\]
We apply \eqref{eq:integer}, using partial summation in the first term to
remove the weight $\log n$. The two terms together contribute at most a
constant times
\[
 (\log P)^2\sum_{m\le P^{1/2}}(P/m)^{1-\sigma}
 \ll P^{1-\sigma/2}(\log P)^2,
\]
where we may assume $0<\sigma<1$. The third term of
\eqref{eq:vaughan} vanishes on $(P,P']$.

\smallskip
\noindent\emph{The bilinear term.}
For the last term of \eqref{eq:vaughan}, first divide the ranges of the
two variables into dyadic intervals $m\sim M$, $n\sim N$, and then
separate the residue classes modulo $q$. We write $m\sim M$ for
$M<m\le2M$, and similarly for $n$. Thus $MN\asymp P$, and $M,N\gg P^{1/4}$
because both coefficient sequences vanish on $[1,U]$. Each compatible pair
of classes gives a sum of the form
\[
 S=\sum_{\substack{m\sim M,\ n\sim N\\P<mn\le P'}}
      a_m b_n\,\e\bigl(w/(mn)\bigr),
\]
with the congruence conditions understood. The divisor bound gives
$a_m,b_n\ll_\nu P^\nu$ for every $\nu>0$. Cauchy's inequality in $m$ and
expansion of the square give
\begin{equation}\label{eq:bilinear}
 |S|^2\ll_\nu P^{4\nu}M
 \sum_{n_1,n_2\sim N}
 \left|\sum_{m\in I(n_1,n_2)}
     \e\left(\frac{w}{m}\left(\frac1{n_1}-\frac1{n_2}\right)\right)\right|.
\end{equation}
Here the inner sum runs over the fixed residue class of $m$ in the
intersection of $(M,2M]$ with the two intervals $(P/n_i,P'/n_i]$.

Choose $0<\gamma<\min(\xi/2,1/8)$. There are $O(N^2P^{-\gamma})$ pairs
with $|n_1-n_2|\le NP^{-\gamma}$, since $NP^{-\gamma}\gg1$. For these
pairs we bound the inner sum trivially by $O(M)$. For the remaining pairs
we set $v=w(1/n_1-1/n_2)$ and obtain
\[
 P^{\xi-\gamma}\ll
 \frac{|v|}{M}\asymp\frac{|w|}{P}\frac{|n_1-n_2|}{N}\ll P^B .
\]
Since $P^{1/4}\ll M\ll P$, we may apply \eqref{eq:integer} with $Y=M$. The
inner sum is therefore $O(M^{1-\sigma'})$ for some $\sigma'>0$, and hence
\[
 |S|^2\ll_\nu P^{4\nu}M^2N^2
       \bigl(P^{-\gamma}+M^{-\sigma'}\bigr).
\]
Choose $4\nu<\min(\gamma,\sigma'/4)$. Summing these estimates over the
$O_q((\log P)^2)$ blocks gives \eqref{eq:mangoldt}.

The contribution of prime powers of exponent at least two to the weighted
sum is $O(P^{1/2}(\log P)^2)$. We discard these terms and remove the
weight $\log p$ by partial summation. This proves
Proposition~\ref{prop:recip}.\qed

\subsection*{Supplementary material}
The complete Lean~4 formalization of the main results is available at
\url{https://github.com/tomcatpyr/long-gaps-lean}.

\end{document}